\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,booktabs}
\usepackage{tikz}
\usepackage{enumitem}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={An undecidable threshold for Sperner capacity},
pdfauthor={Mack Grenfell},
pdfsubject={Information theory and combinatorics. Arguments developed by OpenAI Codex agents; checked, repaired and written by Claude Opus 5.6, under Mack Grenfell's direction. No human mathematical review or peer review.},
linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -1ex minus -.2ex}{1.3ex plus .2ex}{\normalfont\Large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\GG}{\mathcal G_w}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\minrk}{\operatorname{minrk}}
\newcommand{\join}{\vee}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries An undecidable threshold\\
for Sperner capacity\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill v1.0.0 \enspace 2 January 2027\par}
\vspace{14pt}
\small\textbf{Abstract.}
The Sperner capacity of a directed graph is the growth rate of the
largest codes in which every ordered pair of words is separated, in that
order, by an arc in some position. It extends Shannon's zero-error
capacity from graphs to directed graphs. We prove that for every integer
$t\ge54$ no algorithm decides whether a given finite directed graph has
capacity greater than $t$, even when the graph comes with $t$ vertices
that are joined to one another in both directions. We also give a family
of undirected graphs for which no algorithm decides whether Shannon
capacity is additive, or multiplicative, against an explicit sequence of
test graphs. Both results concern exact comparison. They leave open
whether the Shannon capacity of a single undirected graph can be compared
with a number.\par
\endgroup

\section{The question and the answer}\label{intro}
Let $D$ be a finite directed graph without loops. Arcs in both directions
between two vertices are allowed. A \emph{code of length $n$} is a set of
words of length $n$ over the vertices of $D$ such that, for every ordered
pair $(u,v)$ of distinct words in it, some position $i$ has an arc
$u_i\to v_i$. Let $a_n(D)$ be the size of a largest code of length $n$.
Concatenation shows $a_{m+n}(D)\ge a_m(D)a_n(D)$, so the limit
\[
   C(D)=\lim_{n\to\infty}a_n(D)^{1/n}=\sup_{n\ge1}a_n(D)^{1/n}
\]
exists. Its logarithm is the \emph{Sperner capacity} of Gargano, K\"orner
and Vaccaro \cite{GKV}. We work with $C(D)$ itself, as Alon does
\cite{AlonDigraphs}. A \emph{two-way clique} is a set of vertices with
arcs in both directions between any two of them. A two-way clique of size
$t$ is a code of length one, so it gives $C(D)\ge t$.

\begin{theorem}\label{main}
Let $t\ge54$ be an integer. No algorithm decides, given a finite loopless
directed graph $D$ and a two-way clique of size $t$ in $D$, whether
$C(D)>t$.
\end{theorem}

The input is one directed graph, and the only alternatives are $C(D)=t$
and $C(D)>t$. The second can be confirmed by search, since
$a_n(D)>t^n$ for some $n$. Hence the directed graphs of capacity exactly
$t$ with a given two-way clique of size $t$ cannot be listed by any
algorithm. This has two quantitative consequences.

\begin{corollary}\label{gaps}
Fix an integer $t\ge54$, and consider directed graphs $D$ with a two-way
clique of size $t$.
\begin{enumerate}
\item There is no computable function $N(D)$ such that $C(D)>t$ implies
$a_n(D)>t^n$ for some $n\le N(D)$.
\item There is no computable function $\gamma(D)>0$ with rational values
such that $C(D)>t$ implies $C(D)\ge t+\gamma(D)$.
\end{enumerate}
\end{corollary}

The theorem is about exact comparison. It does not say that $C(D)$ is
hard to approximate, and it does not show that $C$ is a noncomputable
function.

\topic{Undirected graphs}
For an undirected graph $G$, call two distinct vertices confusable if
they are adjacent. Let $\alpha(G)$ be the independence number, $\boxtimes$
the strong product, $\sqcup$ the disjoint union and
$\Theta(G)=\sup_n\alpha(G^{\boxtimes n})^{1/n}$ the Shannon capacity
\cite{Shannon}. Replacing each pair of distinct nonadjacent vertices by
two opposite arcs gives a directed graph $G^*$ with $\Theta(G)=C(G^*)$.
We do not obtain Theorem~\ref{main} for directed graphs of this form.
What the method gives is a statement about one graph tested against a
sequence. For a prime power $q$ and $d\ge1$ let $F_d=F_d(q)$ be the graph
whose vertices are the pairs $(x,y)$ of a column $x$ and a row $y$ of
length $d$ over $\F_q$ with $yx=1$. Two distinct pairs $(x,y),(x',y')$
are adjacent if $yx'\ne0$ or $y'x\ne0$. We will see that $\Theta(F_d)=d$.

\begin{theorem}\label{family}
There is an algorithm that turns a word $w$ in the generators of a
certain fixed group $\Gamma$ into a finite graph $H_w$ with an
independent set of size $20$, such that the following holds for every
odd prime power $q$.
\begin{enumerate}
\item If $w\ne1$ in $\Gamma$, then for every $d\ge1$
\[
 \Theta(H_w\boxtimes F_d)=20d \qquad\text{and}\qquad
 \Theta(H_w\sqcup F_d)=20+d .
\]
\item If $w=1$ in $\Gamma$, then there is a $d$ with
\[
 \Theta(H_w\boxtimes F_d)>20d \qquad\text{and}\qquad
 \Theta(H_w\sqcup F_d)>20+d .
\]
\end{enumerate}
No algorithm decides which case holds. This remains so if one only
considers inputs with
$\alpha(H_w)=\Theta(H_w)=\vartheta(H_w)=20$, where $\vartheta$ is the
Lov\'asz number.
\end{theorem}

Under the final promise both capacities are known integers attained by
single letters, and the undecidable question is whether combining the two
graphs ever gains anything. Alon showed that
$\Theta(G\sqcup H)>\Theta(G)+\Theta(H)$ can occur \cite{AlonUnion}.

\topic{Earlier work}
On the problem of determining the Shannon capacity of an input graph, Alon
writes that ``It is not even known if this problem is decidable''
\cite{AlonPowers}. Boche and
Deppe study its computability and relate it to converging upper bounds
\cite{BD20,BD21}. For directed graphs, Zhou's preprint
\cite[Theorem~1.2]{Zhou} proves that $C(D)>2$ holds exactly when $D$
contains a certain orientation of an odd cycle, and that this can be
tested in linear time. So, if that preprint is correct, the comparison
with two is easy while the comparison with any integer from $54$ on is
undecidable. Neither result covers the integers from $3$ to $53$. Recent
preprints of Goel \cite{Goel} and Shah \cite{Shah} prove that it is
undecidable whether a Shannon capacity is \emph{attained} at some finite
length, for graphs whose capacity is known. That is a different question
from comparing the value with a number. Nunley's preprint
\cite[Theorem~1]{Nunley} shows that, for a fixed rational $q$, one can
decide whether the broadcast rate of an index coding problem is at most
$q$ if and only if $q\le2$, and likewise for fractional Haemers bounds. It
uses the same theorem on groups as we do. Those quantities are not the
capacities studied here. For quantum channels, Bhattacharyya, Mehta and
Zhao \cite[Theorem~1.2]{BMZ} prove that the threshold problem is
undecidable for a restricted entanglement-assisted zero-error capacity of
a single channel use. Ganz \cite{Ganz} characterises the affine
inequalities that hold between the logarithms of independence numbers,
capacities and fractional Haemers bounds of products. An earlier paper of this author \cite{FH}
constructs a graph whose fractional Haemers bound is a noncomputable
number, but whose Shannon capacity is a known integer. We found no
earlier undecidability result for Sperner capacity.

The upper bounds below are the fractional form of Haemers' rank bound
\cite{Haemers}, introduced by Blasiak and developed by Bukh and Cox
\cite{BC}, used for directed graphs. Ordered lists of words, in
which only earlier words need to send arcs to later ones, were used for
Sperner capacity in \cite{KPS}. Encoding a word problem by
commuting involutions, and reading a relation from a diagram of
commuting contexts, is a technique of Slofstra \cite{Slofstra}. The
$3\times3$ square in Section~\ref{presentation} goes back to Mermin
\cite{Mermin}.

\topic{Plan}
Section~\ref{bounds} gives an upper bound by rank and a lower bound by
ordered lists. Section~\ref{presentation} turns a word $w$ into a finite
set of \emph{contexts}, each a list of $20$ sign patterns, and into a
directed graph $A_w$ on all the patterns. If $w\ne1$, permutation models
of the group give $C(A_w)\le20$ (Section~\ref{models}). If $w=1$, one of
the letters is forced to be trivial although four patterns give it the
sign $-1$ (Section~\ref{identity}). Sections~\ref{grid} and~\ref{list}
draw the proof of this contradiction on a square grid and read off a code
that beats the rank bound by exactly four words. Section~\ref{proof}
assembles the directed graph, and Section~\ref{undirected} proves
Theorem~\ref{family}.

\topic{Provenance}
OpenAI Codex agents developed the arguments. Claude Opus 5.6 checked
them, repaired gaps, shortened two of the constructions and wrote the
paper, under Mack Grenfell's direction.
No person has checked the mathematics, and it has not been peer reviewed.

\section{An upper bound and a lower bound}\label{bounds}
Let $D$ be a loopless directed graph and $\F$ a field. A
\emph{representation of $D$ of ratio $b/r$ over $\F$} consists of matrices
$X_v$ of size $b\times r$ and $Y_v$ of size $r\times b$ for each vertex
$v$, with $r\ge1$, such that
\begin{equation}\label{rep}
   Y_vX_v=I_r,\qquad Y_uX_v=0\quad\text{whenever }u\to v .
\end{equation}
The \emph{two-way join} $D\join D'$ is the disjoint union of $D$ and $D'$
with arcs in both directions added between every vertex of $D$ and every
vertex of $D'$.

\begin{lemma}\label{upper}
If $D$ has a representation of ratio $b/r$ over some field, then
$C(D)\le b/r$. If $D$ and $D'$ have representations over $\F$ of ratios
$b/r$ and $b'/r'$, then $D\join D'$ has one of ratio $b/r+b'/r'$.
\end{lemma}
\begin{proof}
Let $S$ be a code of length $n$. For $u\in S$ put
$X_u=X_{u_1}\otimes\cdots\otimes X_{u_n}$ and define $Y_u$ in the same
way. Then $Y_uX_u=I_{r^n}$. For distinct $u,v\in S$ some factor of
$Y_uX_v=\bigotimes_iY_{u_i}X_{v_i}$ vanishes, so $Y_uX_v=0$. Placing the
$Y_u$ below one another and the $X_v$ side by side therefore gives two
matrices whose product is the identity of order $|S|r^n$. The product
passes through a space of dimension $b^n$. Hence $|S|\le(b/r)^n$.

For the join, replace $X_v,Y_v$ by $r'$ diagonal copies for
$v\in D$, and by $r$ diagonal copies for $v\in D'$. Both parts now have
block size $rr'$, in dimensions $br'$ and $b'r$. Place them in
complementary summands of a space of dimension $br'+b'r$.
\end{proof}

\begin{lemma}\label{lower}
Let $u_1,\ldots,u_M$ be words of length $\ell$ over $D$ such that for all
$i<j$ some position $s$ has an arc $(u_i)_s\to(u_j)_s$. Then
$C(D)\ge M^{1/\ell}$.
\end{lemma}
\begin{proof}
The words of length $n$ over the alphabet $\{1,\ldots,M\}$ fall into at
most $(n+1)^M$ classes according to how often each symbol occurs. Fix a
class $T$ with at least $M^n/(n+1)^M$ members, and send
$I=(I_1,\ldots,I_n)\in T$ to the concatenation $u_{I_1}\cdots u_{I_n}$.
Let $I,J\in T$ be distinct. Since they contain the same symbols with the
same multiplicities, neither $I_s\le J_s$ for all $s$ nor $I_s\ge J_s$
for all $s$ is possible. So some $s$ has $I_s<J_s$, which gives an arc
from the image of $I$ to that of $J$, and some other $s$ has $J_s<I_s$,
which gives an arc in the opposite direction. As $D$ has no loops the
images are distinct. Hence $a_{\ell n}(D)\ge M^n/(n+1)^M$. Take
$n$th roots and let $n\to\infty$.
\end{proof}

We say that the words $u_1,\ldots,u_M$ of the lemma form an
\emph{ordered list}. Only the earlier word of each pair has to send an
arc.

\topic{Directed graphs of vector pairs}
Let $S$ be a finite set of pairs $(x,y)$, where $x$ is a column and $y$ a
row of length $d$ with integer entries and $yx\ne0$. Let $\mathcal D(S)$
be the directed graph on $S$ with an arc $(x,y)\to(x',y')$ when $yx'=0$.
It has no loops. The matrices $X=x$ and $Y=y/(yx)$ form a representation
over $\Q$ of ratio $d/1$, so $C(\mathcal D(S))\le d$. If $S$ contains the
$d$ pairs of a standard basis vector and its dual, these form a two-way
clique and $C(\mathcal D(S))=d$. Scaling $x$ or $y$ does not affect the
arcs.

\section{From a word to commuting involutions}\label{presentation}

\topic{The group}
We use the following theorem. A group is \emph{sofic} if its finite parts
can be approximated by permutations, in the precise form recalled in
Section~\ref{models}.

\begin{theorem}[{K\"uhne and Yashfe \cite[Theorem~2.11]{KY}}]\label{source}
There exists a finitely presented, torsion-free sofic group with an
undecidable word problem.
\end{theorem}

\noindent The group is a solvable group constructed by Baumslag,
Gildenhuys and Strebel \cite{BGS}, and solvable groups are sofic. Fix such a group
$\Gamma=\langle S\mid R\rangle$, where the relators in $R$ are nonempty
words, and let $w=w_1\cdots w_m$ be a word in
$S$ and formal inverses. The words equal to $1$ in $\Gamma$ can be
enumerated, by listing products of conjugates of relators. Hence the
words different from $1$ cannot be.

\topic{A multiplication table}
From $w$ we compute a finite set $P$ of labels and a finite list of
\emph{table equations} $gh=s$ with $g,h,s\in P$. The set $P$ contains a
label $e$, two labels $\sigma,\bar\sigma$ for each $\sigma\in S$, and two
labels $y,\bar y$ for one new generator $y$. Include the equations
$\sigma\bar\sigma=e$ and $\bar\sigma\sigma=e$ for $\sigma\in S\cup\{y\}$.
Read each relator $r_1\cdots r_n\in R$ by its partial products, using new
labels $p_1,\ldots,p_{n-1}$ for that relator, through the equations
\[
  e\,r_1=p_1,\quad p_1r_2=p_2,\quad\ldots,\quad p_{n-1}r_n=e .
\]
Read the word $y\,w\,y^{-1}w^{-1}$ in the same way, with new labels for
the partial products, but ending at a new label $z$ in place of $e$.
Finally include $eg=g$ and $ge=g$ for every $g\in P$.

\begin{lemma}\label{semigroup}
If $w=1$ in $\Gamma$, then the one-letter word $z$ can be turned into the
one-letter word $e$ by a finite sequence of steps
$u\,g\,h\,v\leftrightarrow u\,s\,v$, where $gh=s$ is a table equation and
$u,v$ are words over $P$, possibly empty.
\end{lemma}
\begin{proof}
Such steps generate equality in the semigroup presented by the generators
$P$ and the table equations. In this semigroup $e$ is a two-sided
identity, each of $S\cup\{y\}$ has a two-sided inverse, and the partial
products are products of these generators and inverses. So it is a group
generated by $S\cup\{y\}$. The relators in $R$ hold in it, and therefore
$w=1$ there, and $z=ywy^{-1}w^{-1}=e$.
\end{proof}

\topic{Letters}
Use five \emph{sites} $1,\ldots,5$. Here are the letters, together with
the operators that we have in mind. Let permutation matrices $T_g$ act on
a space $\Q^2\otimes\Q^n$, where the first factor is called the
\emph{bit}, with $T_e=I$ and with $T_z$ the flip of the bit. Put
\begin{equation}\label{space}
  V=\Q^5\otimes\Q^2\otimes\Q^n\otimes\Q^2,
\end{equation}
for the site, the bit, a point in $\{1,\ldots,n\}$ and an auxiliary bit.
\begin{itemize}
\item $U_{ij}(g)$ for $i\ne j$ and $g\in P$. The operator exchanges sites
$i$ and $j$, applying $T_g$ on the way from $i$ to $j$ and $T_g^{-1}$ on
the way back. It fixes the other sites and the auxiliary bit. Its
\emph{support} is $\{i,j\}$.
\item $R_{i,b}$ for a site $i$ and $b\in\{0,1\}$. The operator is $-1$
where the site is $i$ and the bit is $b$, and $+1$ elsewhere. Its support
is $\{i\}$.
\end{itemize}
These are the \emph{basic letters}. There are three further kinds.
\begin{itemize}
\item For two letters $x=U_{ij}(g)$ and $x'=U_{kl}(h)$ with disjoint
supports, one letter $[xx']=[x'x]$ for their product.
\item For $i\ne j$, $g\in\{e,z\}$ and $b\in\{0,1\}$, eight private
letters, described below as the \emph{gadget} $(i,j,g,b)$.
\item One letter $Z$, for the product $R_{1,0}R_{1,1}$.
\end{itemize}

\topic{Contexts}
A \emph{context} $C$ is a finite set of letters, together with commuting
signed permutation matrices $\tau_C(x)$ of order $20$ and square $I$, one
for each $x\in C$. The matrices act on \eqref{space} with $n=1$. They are
given by the operators above, in contexts of types (1) to (3) with every
$T_g$ replaced by the identity, and in types (4) and (5) with $T_e=I$ and
$T_z$ the flip of the bit. The space $\Q^{20}$ is the direct sum of
the joint eigenspaces of the matrices $\tau_C(x)$. Give $C$ exactly $20$
\emph{labels}: for each joint eigenspace, as many labels as its dimension.
A label $\lambda$ of $C$ records the eigenvalue $\lambda(x)\in\{1,-1\}$
of each $x\in C$. Different labels may have the same signs. Here are all
the contexts.
\begin{enumerate}
\item[(1)] $\{x,x'\}$ for any two basic letters with disjoint supports,
and $\{R_{i,0},R_{i,1}\}$ for each site $i$.
\item[(2)] $\{x,x',[xx']\}$ for any two letters $x=U_{ij}(g)$,
$x'=U_{kl}(h)$ with disjoint supports, where $\tau([xx'])=\tau(x)\tau(x')$.
\item[(3)] For distinct sites $i,j,k,l$ and $g,h\in P$, put
\begin{equation}\label{MN}
   M=[\,U_{ij}(g)\,U_{lk}(h)\,],\qquad N=[\,U_{jk}(h)\,U_{il}(g)\,].
\end{equation}
There is a context $\{M,N\}$. For each table equation $gh=s$ there is
also a context $\{M,N,[U_{ik}(s)U_{jl}(e)]\}$. In both of them
$\tau(M)$ and $\tau(N)$ are the products of the two swaps, and in the
second the third matrix is $\tau(M)\tau(N)$.
\item[(4)] Seven contexts for each gadget, listed in \eqref{square}.
\item[(5)] $\{R_{1,0},R_{1,1},Z\}$ with
$\tau(Z)=\tau(R_{1,0})\tau(R_{1,1})$.
\end{enumerate}
In type (3) with trivial $T_g$, the matrix $\tau(M)$ exchanges the sites
$i,j$ and the sites $l,k$, while $\tau(N)$ exchanges $j,k$ and $i,l$.
They commute, and the product exchanges $i,k$ and $j,l$. In (5),
$\tau(Z)$ is $-1$ exactly on site $1$. Hence
\begin{equation}\label{four}
   \text{exactly four of the $20$ labels of context (5) have }\lambda(Z)=-1 .
\end{equation}
Here the two bits at site $1$ contribute two dimensions each.

\topic{The gadget}
Let $i\ne j$, $g\in\{e,z\}$ and $b\in\{0,1\}$. Put $b'=b$ if $g=e$ and
$b'=1-b$ if $g=z$. Write $a=U_{ij}(g)$, $r=R_{i,b}$ and $r'=R_{j,b'}$. As
operators these satisfy $ara=r'$, and we want to express this relation
through commuting letters only. The private letters are written
$\Delta,c,d,[ac],[dr],[ad],[cr]$ and $f$. The contexts are
$\{r,r',\Delta\}$, the three rows of the square
\begin{equation}\label{square}
\begin{array}{ccc}
 a&c&[ac]\\[1pt]
 d&r&[dr]\\[1pt]
 [ad]&[cr]&f
\end{array}
\end{equation}
its first two columns, and $\{[ac],[dr],f,\Delta\}$, which is the third
column with $\Delta$ added. The matrices are as follows. Put
$\Delta=rr'$. Let $E$ be the subspace on which $\Delta=-1$. It is spanned
by the vectors at site $i$ with bit $b$ and at site $j$ with bit $b'$. On
$E$ let $c$ exchange the two values of the auxiliary bit and let $d$ be
$1$ on one value and $-1$ on the other. Off $E$ let $c=d=I$. The letters
$[ac],[dr],[ad],[cr]$ are the products that their names show, and
$f=[ad][cr]$.

\begin{lemma}\label{gadget}
These matrices are signed permutation matrices of square $I$ that commute
within each of the seven contexts. The product of the letters is $I$ in
each context. This holds on \eqref{space} for every $n$, if $T_e=I$ and
$T_z$ is the flip of the bit.
\end{lemma}
\begin{proof}
The operator $a$ exchanges the two parts of $E$, so it preserves $E$ and
commutes with $\Delta$, $c$ and $d$. Also $r$ commutes with $c$ and $d$.
On $E$ we have $ar=-ra$, since $r$ is $-1$ on one of the exchanged parts
and $1$ on the other, and $cd=-dc$. Off $E$ we have $r=c=d=I$. So
$a,r$ anticommute exactly where $c,d$ do. It follows that $[ac]$ commutes
with $[dr]$ and that $[ad]$ commutes with $[cr]$, since each exchange
produces two signs on $E$ and none off $E$. All of these products, and
$f$, are then involutions. Moving $d$ past $r$ and $a$, and then $c$ past
$r$ and $a$, gives
\[
 [ac][dr]f=a\,c\,d\,r\,a\,d\,c\,r=a\,c\,r\,a\,c\,r=a\,r\,a\,r=r'r=\Delta .
\]
So $f=[ac][dr]\Delta$ commutes with $[ac]$, $[dr]$ and $\Delta$, and the
product of these four letters is $I$. In the other six contexts the last
letter is by definition the product of the first two.
\end{proof}

\topic{The directed graph of labels and the group}
Let $A_w$ be the directed graph whose vertices are all the labels of all
the contexts. Join two distinct labels of the same context in both
directions. Join labels $\lambda,\mu$ of different contexts $C,C'$ in both
directions if $\lambda(x)\ne\mu(x)$ for some $x\in C\cap C'$. There are no
other arcs. Two labels are \emph{confusable} if they are equal or not
joined. So confusable labels of different contexts agree on all common
letters, and confusable labels of one context are equal. The labels of
one context form a two-way clique of size $20$.

Let $\GG$ be the group generated by all letters, subject to the relations
$x_1x_2\cdots x_s=1$ for every word $x_1\cdots x_s$ in the letters of one
context $C$ with $\lambda(x_1)\cdots\lambda(x_s)=1$ for all labels
$\lambda$ of $C$. We call such a word a \emph{$C$-relator}. Since the
$\tau_C(x)$ are commuting involutions, every letter of $\GG$ has square
$1$, letters in a common context commute, and the product relations
stated above for the matrices of one context hold in $\GG$. By moving
letters as in the displayed line of the last proof, which used only
commutations within contexts, the gadget gives $arar=\Delta=rr'$ in
$\GG$. Hence $ara=r'$, that is
\begin{equation}\label{conj}
  U_{ij}(e)R_{i,b}U_{ij}(e)=R_{j,b},\qquad
  U_{ij}(z)R_{i,b}U_{ij}(z)=R_{j,1-b}\qquad\text{in }\GG .
\end{equation}
The contexts, the graph $A_w$ and a finite set of defining relations are
all computed from $w$ without knowing whether $w=1$.

\section{A trivial word forces \texorpdfstring{$Z=1$}{Z=1}}\label{identity}

\begin{proposition}\label{trivial}
If $w=1$ in $\Gamma$, then $Z=1$ in $\GG$.
\end{proposition}

We carry a sign from site to site. A \emph{route} is a sequence
$i_0,\ldots,i_n$ of sites, $n\ge0$, in which any two entries at distance
one or two are different. Because there are five sites, we have the
following.
\begin{enumerate}
\item[(a)] If $X$ is a set of at least three sites and $k\in X$, there
are routes of every length inside $X$ ending at $k$. Run through three
elements of $X$ cyclically.
\item[(b)] If $i,j,j'$ are sites with $i\notin\{j,j'\}$, there are routes
of every length ending at $i$ whose last entry but one, if there is one,
is not $j$ or $j'$. Run cyclically through $i$, a site
$m\notin\{i,j,j'\}$ and a third site, so that $m$ always comes just
before $i$.
\end{enumerate}
For a route $\mathbf i=(i_0,\ldots,i_n)$ and a word
$\mathbf g=(g_1,\ldots,g_n)$ over $P$ define elements of $\GG$ by
\[
 \rho_0=R_{i_0,0},\qquad
 \rho_s=U_{i_{s-1}i_s}(g_s)\,\rho_{s-1}\,U_{i_{s-1}i_s}(g_s)
 \quad(1\le s\le n),
\]
and call $\rho_n$ the \emph{transport} of $\mathbf g$ along $\mathbf i$.

\begin{lemma}\label{twostep}
Let $i,j,k,l$ be distinct sites, $g,h\in P$ and $\rho\in\GG$. Put
$\rho'=U_{ij}(g)\rho U_{ij}(g)$ and $\rho''=U_{il}(g)\rho U_{il}(g)$.
Suppose that $\rho$, $\rho'$ and $\rho''$ commute with every basic letter
whose support avoids $i$, $j$ and $l$ respectively. Then, with $M,N$ as in
\eqref{MN},
\[
 U_{jk}(h)\rho'U_{jk}(h)=U_{lk}(h)\rho''U_{lk}(h)=(MN)\rho(MN)^{-1}.
\]
If moreover $gh=s$ is a table equation, all three are equal to
$U_{ik}(s)\rho U_{ik}(s)$.
\end{lemma}
\begin{proof}
In $\GG$ the letter $M$ is the product of the commuting letters
$U_{ij}(g),U_{lk}(h)$, and $N$ is the product of the commuting letters
$U_{jk}(h),U_{il}(g)$, by contexts of type (2). Since $U_{lk}(h)$ commutes
with $\rho$, we get $M\rho M=\rho'$. Since $U_{il}(g)$ commutes with
$\rho'$, we get $N\rho'N=U_{jk}(h)\rho'U_{jk}(h)$. So the first element is
$NM\rho MN$. In the same way $U_{jk}(h)$ commutes with $\rho$ and
$U_{ij}(g)$ commutes with $\rho''$, so the second element is
$MN\rho NM$. By the contexts of type (3), $MN=NM$. If $gh=s$, then
$MN=U_{ik}(s)U_{jl}(e)$, where $U_{jl}(e)$ commutes with $U_{ik}(s)$ and
with $\rho$.
\end{proof}

\begin{lemma}\label{transport}
For every $n\ge0$ and every word $\mathbf g$ of length $n$ the following
hold.
\begin{enumerate}
\item[$(\mathrm P_n)$] The transport of $\mathbf g$ along a route depends
only on $\mathbf g$ and the last site $k$ of the route. We denote it by
$\rho_k(\mathbf g)$.
\item[$(\mathrm Q_n)$] The element $\rho_k(\mathbf g)$ commutes with every
basic letter whose support does not contain $k$.
\end{enumerate}
\end{lemma}
\begin{proof}
First, $(\mathrm P_n)$ implies $(\mathrm Q_n)$. The support of a basic
letter $x$ has at most two sites, so at least three sites lie outside it,
among them $k$. By (a) there is a route ending at $k$ that avoids the
support of $x$. All letters used in the transport along it have support
disjoint from that of $x$, so $x$ commutes with them by contexts of type
(1).

The statement $(\mathrm P_0)$ is trivial. For $(\mathrm P_1)$ let $(j,k)$
and $(l,k)$ be routes with $j\ne l$, and choose a site $i$ different from
$j,k,l$. Apply Lemma~\ref{twostep} to $\rho=R_{i,0}$ with $e$ in place of
$g$ and $g_1$ in place of $h$. By \eqref{conj}, $\rho'=R_{j,0}$ and
$\rho''=R_{l,0}$, so the hypotheses hold by contexts of type (1). The
conclusion says that the two transports of $g_1$ agree.

Let $n\ge2$ and suppose the lemma is known for smaller lengths. Consider
two routes of length $n$ ending at $k$, with last entries but one $j$ and
$l$. If $j=l$, then $(\mathrm P_{n-1})$ gives the claim. Let $j\ne l$.
Choose $i\notin\{j,k,l\}$ and, by (b), a route of length $n-2$ ending at
$i$ whose last entry but one is not $j$ or $l$. Appending $j,k$ to it
gives a route, and so does appending $l,k$. Write
$\mathbf g=(\mathbf u,g,h)$ and $\rho=\rho_i(\mathbf u)$. By
$(\mathrm P_{n-1})$, the two given transports are
$U_{jk}(h)\rho'U_{jk}(h)$ and $U_{lk}(h)\rho''U_{lk}(h)$, with
$\rho'=U_{ij}(g)\rho U_{ij}(g)=\rho_j(\mathbf u,g)$ and
$\rho''=U_{il}(g)\rho U_{il}(g)=\rho_l(\mathbf u,g)$. The hypotheses of
Lemma~\ref{twostep} are $(\mathrm Q_{n-2})$ and $(\mathrm Q_{n-1})$.
Hence the two transports agree.
\end{proof}

\begin{lemma}\label{table}
Let $gh=s$ be a table equation and let $\mathbf u,\mathbf v$ be words over
$P$, possibly empty. Then
$\rho_{k'}(\mathbf u,g,h,\mathbf v)=\rho_{k'}(\mathbf u,s,\mathbf v)$ for
every site $k'$.
\end{lemma}
\begin{proof}
Let $\mathbf v$ have length $m$. Choose sites from right to left. Put
$k_m=k'$, then choose $k_{m-1},\ldots,k_1,k_0$, each different from the
next two entries to its right as far as these exist. Write $k=k_0$. Choose
$i$ different from $k$ and $k_1$, then $j$ different from $i,k,k_1$, then
$l$ different from $i,j,k$. If $m=0$ there is no $k_1$, and the conditions
on it are dropped. By (b) take a route ending at $i$, of the
length of $\mathbf u$, whose last entry but one is not $j$ or $k$. Then
both
\[
 \ldots,i,j,k,k_1,\ldots,k_m\qquad\text{and}\qquad
 \ldots,i,k,k_1,\ldots,k_m
\]
are routes. Put $\rho=\rho_i(\mathbf u)$, and let $n$ be the length of
$\mathbf u$. By $(\mathrm P_n)$ this element can be
computed along any route ending at $i$, in particular along one that can be
continued to $l$. So in the notation of Lemma~\ref{twostep} we have
$\rho'=\rho_j(\mathbf u,g)$ and $\rho''=\rho_l(\mathbf u,g)$, and
$(\mathrm Q_n)$ and $(\mathrm Q_{n+1})$ give the hypotheses of that lemma. So the transport of
$(\mathbf u,g,h)$ along the first route and that of $(\mathbf u,s)$ along
the second agree when both have arrived at $k$. The remaining steps along
$k_1,\ldots,k_m$ are the same for both.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{trivial}]
By Lemmas~\ref{semigroup} and~\ref{table}, $w=1$ in $\Gamma$ implies
$\rho_1(z)=\rho_1(e)$, where $z$ and $e$ are words of length one. By
\eqref{conj} the left side is $R_{1,1}$ and the right side is $R_{1,0}$.
Hence $Z=R_{1,0}R_{1,1}=1$ by the context of type (5).
\end{proof}

\section{A nontrivial word gives a representation}\label{models}

\begin{proposition}\label{nontrivial}
Let $w\ne1$ in $\Gamma$, let $\F$ be a field of characteristic different
from two and let $\eta>0$. Then $A_w$ has a representation over $\F$ of
ratio less than $20+\eta$. If $\F=\R$, it can be chosen with
$Y_v=X_v^{\mathsf T}$ for every $v$.
\end{proposition}

\topic{Permutations}
For permutations $\pi,\pi'$ of $\{1,\ldots,n\}$ let $\delta(\pi,\pi')$ be
the fraction of points at which they differ. By the definition of
soficity \cite[Definition~2.10]{KY}, for every finite $F\subseteq\Gamma$
and every $\varepsilon>0$ there are an $n$ and a map $\theta$ from $F$ to
the permutations of $\{1,\ldots,n\}$ such that
$\delta(\theta(g)\theta(h),\theta(gh))<\varepsilon$ when $g,h,gh\in F$,
$\delta(\theta(1),\id)<\varepsilon$ if $1\in F$, and
$\delta(\theta(g),\theta(h))\ge1-\varepsilon$ for distinct $g,h\in F$. Let
$1\in F$ and change $\theta(1)$ to $\id$. Call the resulting map $\pi$. By
the triangle inequality
\begin{equation}\label{sofic}
 \pi(1)=\id,\qquad \delta(\pi(g)\pi(h),\pi(gh))\le2\varepsilon,\qquad
 \pi(g)\text{ fixes at most }2\varepsilon n\text{ points if }g\ne1 .
\end{equation}

Let $\ell$ be a large integer and $\varepsilon=\ell^{-3}$. Let $F$ contain the
values in $\Gamma$ of all letters of $S$ and their inverses, of all
partial products of the relators and of $w$ and $w^{-1}$, the
inverses of these elements, and the powers $w^j$ with $|j|\le \ell$. By
\eqref{sofic} and induction on $j$, the permutations $\pi(w)^j$ and
$\pi(w^j)$ differ at no more than $2(j-1)\varepsilon n$ points for
$1\le j\le\ell$. As $\Gamma$ is torsion free, $w^j\ne1$, so $\pi(w)^j$ fixes
at most $2j\varepsilon n$ points. A point on a cycle of $\pi(w)$ of length
$j\le\ell$ is fixed by $\pi(w)^j$. Hence at most
$\ell(\ell+1)\varepsilon n\le2n/\ell$ points lie on cycles of length at most $\ell$,
and there are at most $n/\ell$ longer cycles. So $\pi(w)$ has at most
$3n/\ell$ cycles. In what follows $o(n)$ stands for a quantity which, divided
by $n$, tends to zero as $\ell\to\infty$. The word $w$ and the
presentation are fixed.

\topic{The matrices $T_g$}
On $\Q^2\otimes\Q^n$ we first define permutation matrices $L_g$ for
$g\in P$ with
\begin{equation}\label{L}
 L_e=I,\qquad L_z=J,\qquad \rk(L_gL_h-L_s)=o(n)\quad\text{for every table
 equation }gh=s,
\end{equation}
where $J$ is the flip of the bit. If two permutation matrices differ as
permutations at $\nu$ points, the rank of their difference is at most
$\nu$, so we only count points. For a label $g$ that stands for an element
of $\Gamma$, that is for $e$, for a generator or inverse from $S$, or for
a partial product of a relator, let $L_g=I\otimes\pi(\gamma)$, where
$\gamma$ is this element. The equations among these labels hold up to
$o(n)$ by \eqref{sofic}, and the equations $eg=g=ge$ hold exactly for
all labels.

For the new generator $y$, run along every cycle of $\pi(w)$ and choose
$\zeta_x\in\{0,1\}$ for its points $x$ alternately $0,1,0,1,\ldots$ in
the direction of $\pi(w)$. Let $L_y=L_{\bar y}$ add $\zeta_x$ modulo two
to the bit over the point $x$. This is an involution, so
$y\bar y=e=\bar yy$ holds exactly. Put $W=I\otimes\pi(w)$. The matrix
$L_yWL_y^{-1}W^{-1}$ fixes the point $x$ and adds
$\zeta_x-\zeta_{x'}$ to the bit, where $x'=\pi(w)^{-1}x$. By the
alternation this is $1$ modulo two, except for at most one point of each
cycle. So $L_yWL_y^{-1}W^{-1}$ differs from $J$ at no more than $6n/\ell$ of
the $2n$ basis vectors. For the partial products $p_1,p_2,\ldots$ of
$ywy^{-1}w^{-1}$ take the actual products of the matrices of the letters,
and put $L_z=J$. All equations that define the partial products then hold
exactly, apart from the last one. In the last one, the product of all
letters is compared with $J$. Replacing the product of the matrices of
$w_1,\ldots,w_m$ by $W$, and that of the letters of $w^{-1}$ by $W^{-1}$,
changes $o(n)$ points by \eqref{sofic}. This proves \eqref{L}.

Now put $T_g=L_g^{-1}$. Then $T_e=I$ and $T_z=J$. Taking inverses in
\eqref{L} gives
\begin{equation}\label{T}
   \rk(T_hT_g-T_s)=o(n)\qquad\text{for every table equation }gh=s .
\end{equation}

\topic{Models of the letters}
Let $\mu(x)$ be the operator on \eqref{space} that Section
\ref{presentation} describes for each letter $x$, with these matrices
$T_g$. For $[xx']$ take $\mu(x)\mu(x')$, for the gadgets take the
matrices of Lemma~\ref{gadget}, and for $Z$ take
$\mu(R_{1,0})\mu(R_{1,1})$. All $\mu(x)$ are signed permutation matrices
of order $20n$ with square $I$.

\begin{lemma}\label{local}
For every context $C$ there are a permutation matrix $G_C$ of order $20n$
and matrices
\[
  \mu_C(x)=G_C^{-1}\bigl(\tau_C(x)\otimes I_n\bigr)G_C\qquad(x\in C)
\]
with $\rk(\mu(x)-\mu_C(x))=o(n)$, where the rank may be taken over any
field. Here $\otimes I_n$ refers to the factor $\Q^n$ in \eqref{space}.
\end{lemma}
\begin{proof}
In types (4) and (5), and for contexts of sign letters only,
$\mu(x)=\tau_C(x)\otimes I_n$ exactly, since $T_e$ and $T_z$ act only on
the bit. In the other contexts we remove the matrices $T_g$ by a change of
coordinates at each site. Let $G=\bigoplus_iG_i$, where $G_i$ is a
permutation matrix acting on the bit and the point at site $i$. Then
$G\mu(U_{ij}(g))G^{-1}$ exchanges $i$ and $j$ using $G_jT_gG_i^{-1}$ on
the way from $i$ to $j$. For a single letter $U_{ij}(g)$, possibly
together with a sign letter at another site, take $G_j=T_g^{-1}$ and
$G_i=I$ at all other sites. For two letters with disjoint supports, do
this for both. This gives types (1) and (2).

For type (3) take $G_i=I$, $G_j=G_l=T_g^{-1}$, $G_k=(T_hT_g)^{-1}$ and the
identity at the fifth site. The four maps used by $M$ and $N$ become
\[
 \begin{aligned}
 G_jT_gG_i^{-1}&=I, & G_kT_hG_l^{-1}&=(T_hT_g)^{-1}T_hT_g=I,\\
 G_lT_gG_i^{-1}&=I, & G_kT_hG_j^{-1}&=(T_hT_g)^{-1}T_hT_g=I.
 \end{aligned}
\]
So with $G_C=G$ we have $\mu(M)=\mu_C(M)$ and $\mu(N)=\mu_C(N)$. In
particular these commute. If $gh=s$, let $x=[U_{ik}(s)U_{jl}(e)]$. The
matrix $\mu_C(x)=\mu(M)\mu(N)$ exchanges $j$ and $l$ by the identity, and
it exchanges $i$ and $k$ using $T_hT_g$ from $i$ to $k$ and its inverse on
the way back. The matrix $\mu(x)$ uses $T_s$ and $T_s^{-1}$ instead. With
the auxiliary bit, the difference has rank at most
$4\rk(T_hT_g-T_s)=o(n)$ by \eqref{T}. This estimate came from counting the
basis vectors on which two permutations differ, so it holds over every
field.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{nontrivial}]
Signed permutation matrices make sense over $\F$. Each
$\tau_C(x)$ has square $I$ and $2$ is invertible, so $\F^{20}$ is the
direct sum of the joint eigenspaces of the $\tau_C(x)$, which are the
images of the idempotents
$e_\epsilon=\prod_{x\in C}\tfrac12(1+\epsilon_x\tau_C(x))$ for signs
$\epsilon_x$. The dimensions are the same as over $\Q$. Indeed
$e_\epsilon$ has entries in $\Z[1/2]$, its image in $\Z[1/2]^{20}$ is a
direct summand and hence free, and its rank is preserved on passing to
$\Q$ or to $\F$.

By Lemma~\ref{local} the joint eigenspaces of the $\mu_C(x)$ in $\F^{20n}$
have $n$ times these dimensions. Choose a basis of each and divide it
into blocks of $n$ vectors, one block for each label with these signs.
For a label $\lambda$ of $C$ let $X_\lambda$ have the vectors of its block
as columns, and let $Y_\lambda$ consist of the corresponding $n$ rows of
the dual basis. Thus $Y_\lambda X_\lambda=I_n$, and
$Y_\lambda X_{\lambda'}=0$ for distinct labels of $C$. Moreover
$\mu_C(x)X_\lambda=\lambda(x)X_\lambda$ and
$Y_\lambda\mu_C(x)=\lambda(x)Y_\lambda$.

Let $\nu$ be a label of another context $C'$ and let $x\in C\cap C'$ with
$\lambda(x)\ne\nu(x)$. Then
\[
 \bigl(\lambda(x)-\nu(x)\bigr)Y_\lambda X_\nu
   =Y_\lambda\bigl(\mu_C(x)-\mu_{C'}(x)\bigr)X_\nu
\]
has rank $o(n)$, as both $\mu_C(x)$ and $\mu_{C'}(x)$ are within rank
$o(n)$ of $\mu(x)$. The factor on the left is $\pm2$. So
$\rk(Y_\lambda X_\nu)=o(n)$ for every arc $\lambda\to\nu$ of $A_w$.

It remains to trim. The number of labels is fixed. For each label $\nu$
the vectors $u\in\F^n$ with $Y_\lambda X_\nu u=0$ for all arcs
$\lambda\to\nu$ form a space of dimension $n-o(n)$. Choose a number
$r=n-o(n)$ not larger than any of these dimensions. Let $\Pi_\nu$ be an
$n\times r$ matrix whose columns are independent vectors in this space,
and $\Pi'_\nu$ an $r\times n$ matrix with $\Pi'_\nu \Pi_\nu=I_r$. Replace
$X_\nu,Y_\nu$ by $X_\nu \Pi_\nu,\Pi'_\nu Y_\nu$. Then \eqref{rep} holds, with
ratio $20n/r\to20$.

Over $\R$ the matrices $\mu_C(x)$ are symmetric, being orthogonal
involutions. So the joint eigenspaces are orthogonal, and we can use
orthonormal bases, for which $Y_\lambda=X_\lambda^{\mathsf T}$. Choose
orthonormal columns in $\Pi_\nu$ and $\Pi'_\nu=\Pi_\nu^{\mathsf T}$.
\end{proof}

Lemma~\ref{upper} now gives $C(A_w)=20$ when $w\ne1$.

\section{Drawing the proof on a grid}\label{grid}
Suppose $Z=1$ in $\GG$. All letters have square $1$, so the monoid
presented by the letters and the relations ``$C$-relator${}=1$'' is
already the group $\GG$. Hence the one-letter word $Z$ can be turned into
the empty word by finitely many insertions and deletions of $C$-relators
as contiguous blocks, where the context $C$ may change from step to step.

Use rows of a fixed width $m_1$ whose cells contain letters or
\emph{blanks}. Extend every label by $\lambda(\text{blank})=1$. A
\emph{move} changes a row inside an interval $I$ of consecutive cells,
with a context $C$ such that all letters in $I$ before and after belong to
$C$ and, for every label $\lambda$ of $C$, the product of the signs
$\lambda(\cdot)$ over $I$ is the same before and after. Two rows that are
equal are also related by a move, with $I$ empty.

\begin{lemma}\label{rows}
If $Z=1$ in $\GG$, there are odd numbers $m_1,m_2\ge3$ and rows
$W_0,\ldots,W_{m_2}$ of width $m_1$, such that $W_0$ has $Z$ in its first
cell and blanks elsewhere, $W_{m_2}$ is blank, and each row comes from
the one before by a move.
\end{lemma}
\begin{proof}
Let $m_1\ge3$ be odd and at least the length of every word in the
derivation. Represent a word by its letters in the first cells, followed
by blanks. Exchanging a letter $x$ with a blank in the next cell is a move
on two cells, with any context containing $x$. Every letter is in some
context. To insert a $C$-relator, slide the letters behind the place of
insertion to the right, one exchange at a time, and then write the relator
into the free cells by a move with context $C$. Deletion is the same in
reverse. Repeat the last row until the number of moves is odd and at least
three.
\end{proof}

Now take the grid with vertices $(i,j)$, $0\le i\le m_1$,
$0\le j\le m_2$. The square with lower left corner $(i,j)$ is called
square $(i,j)$. Direct horizontal edges to the right and vertical edges
upwards. Put the cells of $W_j$ on the horizontal edges at height $j$, in
order. We give each edge $\mathsf e$ a context $C(\mathsf e)$ and a sign
function $s_{\mathsf e}$ on labels, and each square a context.

A horizontal edge that carries a letter $x$ gets a context containing $x$,
fixed once for each letter, and $s_{\mathsf e}(\lambda)=\lambda(x)$. For
$x=Z$ this is the context of type (5). An edge that carries a blank gets
any context and $s_{\mathsf e}=1$. Consider the strip between heights $j$
and $j+1$, where the move has interval $I$ and context $C$. A vertical
edge strictly between two cells of $I$ gets the context $C$, and
\[
 s_{\mathsf e}(\lambda)=\prod_{x}\lambda(x),
\]
where $x$ runs over the symbols of $W_j$ and $W_{j+1}$ in the cells of $I$
to the left of the edge. All other vertical edges get $s_{\mathsf e}=1$
and any context. A square whose bottom and top edges are cells of $I$ gets the
context $C$. Any other square has the same symbol below and above. It gets
the context chosen for this symbol, or any context if the symbol is blank.

Every edge of a square $\mathsf q$ with context $C(\mathsf q)$ has a sign
function that makes sense on labels of $C(\mathsf q)$, by the same
formula. The construction has three properties.
\begin{enumerate}
\item[(i)] For each square and each label of its context, the product of
the four signs on its edges is $1$. For a square in the interval $I$ the
signs of the two vertical edges are successive partial products, where
the empty product and the product over all of $I$ are both $1$.
\item[(ii)] Let $\mathsf e$ be an edge of $\mathsf q$, $\lambda$ a label
of $C(\mathsf q)$ and $\mu$ a label of $C(\mathsf e)$. If $\lambda$ and
$\mu$ are confusable, then $s_{\mathsf e}(\lambda)=s_{\mathsf e}(\mu)$.
If $\mathsf e$ carries a letter $x$, both contexts contain $x$ and
confusable labels agree on it. If $\mathsf e$ is a vertical edge inside an
interval, both contexts are the context of the move, so $\lambda=\mu$. In
all other cases the sign is $1$.
\item[(iii)] On the boundary of the grid all signs are $1$, except on the
edge $\mathsf e_0$ from $(0,0)$ to $(1,0)$, which carries $Z$.
\end{enumerate}
No choice of signs on the whole grid is needed, and for $\lambda(Z)=-1$
none would exist. The next section uses only (i) to (iii).

\section{A list that beats the rank bound by four}\label{list}
This section contains the construction on which Theorem~\ref{main}
rests. Write $K=20$ for the number of labels in a context.

\topic{Coordinates}
Give each edge $\mathsf e$ one of $16$ \emph{tags}. The tag records
whether the edge is horizontal or vertical, the parities of the two
coordinates of its starting point, and whether it lies on the boundary of
the grid. For each tag $\tau$ there are two \emph{slots} $\alpha_\tau$ and
$\beta_\tau$, so there are $32$ slots. An edge $\mathsf e$ from $p$ to $q$
with tag $\tau$ has three \emph{positions}
\begin{equation}\label{positions}
 \mathsf e^1=(p,\alpha_\tau),\qquad \mathsf e^2=(p,\beta_\tau),\qquad
 \mathsf e^3=(q,\beta_\tau).
\end{equation}
These are pairs of a grid vertex and a slot. Different edges have
different positions. Indeed the slot shows the tag, the parities show
whether the grid vertex is the start or the end of the edge, and the tag
shows its direction. We think of the positions as three successive
segments of the edge, separated by two nodes, as in Figure~\ref{fig}.

Let $V,E,F$ be the numbers of vertices, edges and squares of the grid, so
$V-E+F=1$. Put $m=m_1+m_2$. Encode the vertex $(i,j)$ as the bit string
\[
   \kappa(i,j)=1^i0^{m_1-i}\,1^j0^{m_2-j}\in\{0,1\}^m .
\]
Moving to a neighbouring vertex changes one bit. We work in the space
\begin{equation}\label{big}
  (\Q^2)^{\otimes m}\otimes\Q^{32}\qquad\text{of dimension } L=32\cdot2^m,
\end{equation}
whose basis consists of all pairs of a bit string and a slot. The $3E$
pairs $(\kappa(v),\sigma)$ for positions $(v,\sigma)$ of edges are called
\emph{legal}, and all others are \emph{padding}.

Let $\varepsilon_0,\varepsilon_1$ be the basis of $\Q^2$ and
$\varepsilon_0^*,\varepsilon_1^*$ the dual basis. Put
$h=\varepsilon_0+\varepsilon_1$ and
$h^*=\varepsilon_0^*-\varepsilon_1^*$, so $h^*h=0$. We write $v$ also for
the basis vector of $(\Q^2)^{\otimes m}$ at $\kappa(v)$. If $p,q$ are neighbours, $p+q$ is a product vector, with factor $h$
at the one bit that changes.

\topic{Columns}
We describe the \emph{nodes} first. A node is a vertex of the grid, or one
of the two nodes $\mathsf e'$ and $\mathsf e''$ on an edge $\mathsf e$,
where $\mathsf e'$ separates $\mathsf e^1,\mathsf e^2$ and $\mathsf e''$
separates $\mathsf e^2,\mathsf e^3$. Every position lies between exactly
two nodes. For a label $\mu$ of $C(\mathsf e)$, the columns are
\begin{equation}\label{columns}
 \mathsf e':\ p\otimes\bigl(\alpha_\tau+s_{\mathsf e}(\mu)\beta_\tau\bigr),
 \qquad
 \mathsf e'':\ (p+q)\otimes\beta_\tau,\qquad
 v:\ v\otimes\sum\sigma ,
\end{equation}
where for a vertex $v$ the sum is over the slots $\sigma$ of the
positions $(v,\sigma)$ next to the node $v$, which are $\alpha$ for edges
that start at $v$ and $\beta$ for edges that end there. Each is a
product in \eqref{big}, and each is supported on legal positions.

\topic{Rows of squares}
Let $\mathsf q$ be the square with lower left corner $(i,j)$, with edges
$\mathsf e_1,\mathsf e_2,\mathsf e_3,\mathsf e_4$ at the bottom, right,
top and left, and tags $\tau_1,\ldots,\tau_4$. The tags are different. Let
$\lambda$ be a label of $C(\mathsf q)$ and $s_1,\ldots,s_4$ the signs it
gives, so $s_1s_2s_3s_4=1$ by (i). Define $\varphi_{\mathsf q}$ on
$(\Q^2)^{\otimes m}$ as the product which has the factor $h^*$ at the two
bits that vary over the corners of $\mathsf q$, and at every other bit the
functional $\varepsilon_0^*$ or $\varepsilon_1^*$ that matches these
corners. It vanishes at all bit strings except those of the four corners,
where it is $1$ at $(i,j)$ and $(i+1,j+1)$ and $-1$ at the other two. The
row of $(\mathsf q,\lambda)$ is $\varphi_{\mathsf q}\otimes\psi$ with
\begin{equation}\label{psi}
 \psi=(\alpha_1^*-\alpha_4^*)+s_1(\alpha_2^*-\beta_1^*)
      +s_1s_2(\beta_3^*-\beta_2^*)+s_4(\beta_4^*-\alpha_3^*),
\end{equation}
where $\alpha_i,\beta_i$ are the slots of $\tau_i$ and the star denotes the
dual basis.

\begin{lemma}\label{squarerow}
\textup{(1)} A legal position at which the row of $(\mathsf q,\lambda)$ is
nonzero is a position of an edge of $\mathsf q$. At the positions of
$\mathsf e_1$ the row is nonzero. \textup{(2)} The row of
$(\mathsf q,\lambda)$ is zero on the column of every vertex and of every
node $\mathsf e''$. It is zero on the column of $(\mathsf e',\mu)$ if
$\lambda,\mu$ are confusable.
\end{lemma}
\begin{proof}
(1) The row is supported on the corners of $\mathsf q$ and the slots of
$\tau_1,\ldots,\tau_4$. The four corners have different parities. So for
each $\tau_i$ there is one corner with the parities of a starting point,
which is the start $p$ of $\mathsf e_i$. An edge with tag $\tau_i$ that
starts at $p$ has the direction of $\mathsf e_i$, so it is $\mathsf e_i$.
In the same way an edge with tag $\tau_i$ that ends at a corner of
$\mathsf q$ is $\mathsf e_i$. The second claim is clear from \eqref{psi}.

(2) By (1) only the nodes of $\mathsf q$ matter, and at a corner only the
two edges of $\mathsf q$ at that corner. At the corners $(i,j)$,
$(i+1,j)$, $(i+1,j+1)$ and $(i,j+1)$ these contribute the slots
$\alpha_1,\alpha_4$, then $\beta_1,\alpha_2$, then $\beta_2,\beta_3$, and
then $\alpha_3,\beta_4$. In each pair the coefficients in \eqref{psi} are
opposite. At a node $\mathsf e''$ the value is a multiple of
$\varphi_{\mathsf q}(p)+\varphi_{\mathsf q}(q)=0$. At $\mathsf e_i'$, if
$\lambda$ and $\mu$ are confusable, then
$s_{\mathsf e_i}(\mu)=s_i$ by (ii), and up to sign the
values are
\[
 1-s_1s_1,\qquad s_1-s_2\,s_1s_2,\qquad -s_4+s_3\,s_1s_2,\qquad
 -1+s_4s_4
\]
for $i=1,2,3,4$. All are zero, the third because $s_1s_2s_3=s_4$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.32cm,y=1.32cm,font=\small,
 vertex/.style={circle,fill=black,inner sep=2.1pt},
 signnode/.style={circle,draw=black,fill=white,line width=.8pt,inner sep=2pt},
 longnode/.style={rectangle,draw=black,fill=black!30,line width=.6pt,inner sep=2.1pt},
 near/.style={line width=1.1pt},
 far/.style={line width=1.1pt,dash pattern=on 3.2pt off 2.4pt}]
\draw[near] (0,0)--(4,0); \draw[far] (4,0)--(6,0);
\draw[near] (6,0)--(6,4); \draw[far] (6,4)--(6,6);
\draw[near] (0,6)--(4,6); \draw[far] (4,6)--(6,6);
\draw[near] (0,0)--(0,4); \draw[far] (0,4)--(0,6);
\foreach \x/\y in {0/0,6/0,6/6,0/6} \node[vertex] at (\x,\y) {};
\foreach \x/\y in {2/0,6/2,2/6,0/2} \node[signnode] at (\x,\y) {};
\foreach \x/\y in {4/0,6/4,4/6,0/4} \node[longnode] at (\x,\y) {};
\node[above=3pt] at (2,0) {$s_1$}; \node[left=4pt] at (6,2) {$s_2$};
\node[below=3pt] at (2,6) {$s_3$}; \node[right=4pt] at (0,2) {$s_4$};
\node[below=5pt] at (1,0) {$1$};
\node[below=5pt] at (3,0) {$-s_1$};
\node[below=5pt] at (5,0) {$s_1$};
\node[right=5pt] at (6,1) {$-s_1$};
\node[right=5pt] at (6,3) {$s_1s_2$};
\node[right=5pt] at (6,5) {$-s_1s_2$};
\node[above=5pt] at (5,6) {$s_1s_2$};
\node[above=5pt] at (3,6) {$-s_1s_2$};
\node[above=5pt] at (1,6) {$s_4$};
\node[left=5pt] at (0,5) {$-s_4$};
\node[left=5pt] at (0,3) {$s_4$};
\node[left=5pt] at (0,1) {$-1$};
\node[below left=3pt] at (0,0) {$(i,j)$};
\node[below right=3pt] at (6,0) {$(i{+}1,j)$};
\node[above right=3pt] at (6,6) {$(i{+}1,j{+}1)$};
\node[above left=3pt] at (0,6) {$(i,j{+}1)$};
\node[align=center] at (3,3) {product of the signs\\$s_1s_2s_3s_4=1$};
\node[above=5pt] at (.95,0) {$\mathsf e_1^1$};
\node[above=5pt] at (3,0) {$\mathsf e_1^2$};
\node[above=5pt] at (5,0) {$\mathsf e_1^3$};
\end{tikzpicture}
\caption{The row of one square. Each edge has three positions. The
solid segments $\mathsf e^1,\mathsf e^2$ are stored at the starting corner
and the dashed segment $\mathsf e^3$ at the end corner. The value of the
row is written outside each segment. Going round the square, the value
changes sign at a black corner and at a grey node $\mathsf e''$, and it is
multiplied by $-s_i$ at a white node $\mathsf e_i'$. After a full turn it
returns to its first value because the product of the four signs is
$1$.}\label{fig}
\end{figure}

\topic{The row of the boundary}
On $(\Q^2)^{\otimes m}$ let $\chi$ be the product with the factor $h^*$ at
every bit. Then $\chi(v)=(-1)^{i+j}$ for $v=(i,j)$. For a boundary tag
$\tau$ let $\epsilon_\tau=1$ if it occurs at the bottom or at the right
side, and $\epsilon_\tau=-1$ if it occurs at the top or left side. This is
well defined. The bottom and top edges start at heights $0$ and $m_2$, the
left and right edges at horizontal coordinates $0$ and $m_1$, and
$m_1,m_2$ are odd. Put
\begin{equation}\label{rootrow}
 \text{root row}=\chi\otimes\sum_\tau
     \epsilon_\tau(\alpha_\tau^*-\beta_\tau^*),
\end{equation}
where $\tau$ runs over the eight boundary tags.

\begin{lemma}\label{boundary}
At legal positions, the root row is nonzero only at positions of boundary
edges. It is zero on the column of every vertex, of every node
$\mathsf e''$, and of every node $\mathsf e'$ with $\mathsf e\ne\mathsf e_0$.
On the column of $\mathsf e_0'$ for a label with sign $-1$ on $Z$ it is $2$.
\end{lemma}
\begin{proof}
The slots that occur belong to boundary tags, which gives the first claim.
Let $\mathsf e$ be a boundary edge from $p$ to $q$ with tag $\tau$. As
$\chi(q)=-\chi(p)$, the values of the root row at
$\mathsf e^1,\mathsf e^2,\mathsf e^3$ are
\[
   \epsilon_\tau\chi(p),\qquad-\epsilon_\tau\chi(p),\qquad
   \epsilon_\tau\chi(p)=-\epsilon_\tau\chi(q).
\]
The value on the column of $\mathsf e''$ is zero. The value on that of
$\mathsf e'$ is $\epsilon_\tau\chi(p)(1-s_{\mathsf e}(\mu))$. By (iii) this
is zero if $\mathsf e\ne\mathsf e_0$. For $\mathsf e_0$ and sign $-1$ it is
$2$. Every boundary vertex $v$ is on exactly two boundary edges. One that
starts at $v$ contributes $\epsilon_\tau\chi(v)$ and one that ends there
contributes $-\epsilon_\tau\chi(v)$. These cancel at a vertex where one of
the edges starts and the other ends and both have the same
$\epsilon_\tau$. This covers all vertices except $(0,0)$, where two edges
with opposite $\epsilon_\tau$ start, and $(m_1,m_2)$, where two edges with
opposite $\epsilon_\tau$ end. There the contributions cancel as well.
\end{proof}

\topic{The list}
Each entry of the list consists of a label, a column and a row. We list
them in this order.
\begin{enumerate}
\item[(A)] \emph{Padding.} For every padding basis element, all $K$ labels
of one fixed context, with this basis vector as the column and its dual as
the row.
\item[(B)] \emph{Squares,} from the top strip down to the bottom strip and
in any order inside a strip. For square $\mathsf q$ with bottom edge
$\mathsf e_1$, all $K$ labels $\lambda$ of $C(\mathsf q)$, with the basis
vector at $\mathsf e_1^1$ as the column and the row of
$(\mathsf q,\lambda)$.
\item[(C)] \emph{The root.} The four labels of $C(\mathsf e_0)$ with sign
$-1$ on $Z$, with the column of $\mathsf e_0'$ and the root row.
\item[(D)] \emph{All other nodes.} For each node, all $K$ labels of one
context, which is $C(\mathsf e)$ for $\mathsf e'$ and arbitrary for the
others. The column is that of the node. The row is the dual basis vector
at the position that joins the node to its \emph{parent}. The parents are
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
node & parent & joined by\\
\midrule
$\mathsf e'$, where $\mathsf e\ne\mathsf e_0$ starts at $p$ & $p$ & $\mathsf e^1$\\
$\mathsf e''$ & $\mathsf e'$ & $\mathsf e^2$\\
$(0,0)$ & $\mathsf e_0'$ & $\mathsf e_0^1$\\
$(i,0)$ with $i>0$ & $\mathsf e''$, $\mathsf e$ the edge from $(i-1,0)$ & $\mathsf e^3$\\
$(i,j)$ with $j>0$ & $\mathsf e''$, $\mathsf e$ the edge from $(i,j-1)$ & $\mathsf e^3$\\
\bottomrule
\end{tabular}
\end{center}
Following parents leads from every node to $\mathsf e_0'$, since $i+j$
decreases from vertex to vertex. List each node after its parent.
\end{enumerate}

\begin{proposition}\label{count}
Assume $Z=1$ in $\GG$. The list has $KL+4$ entries. Every row and every
column is a product in \eqref{big}, every entry has nonzero pairing of its
own row and column, and the row of an earlier entry is zero on the column
of a later entry whenever the two labels are confusable.
\end{proposition}
\begin{proof}
The graph has $V$ vertices and two further nodes on each edge, so there
are $V+2E$ nodes including the root. The number of entries is
\[
 K(L-3E)+KF+4+K(V+2E-1)=KL+K(V-E+F-1)+4=KL+4 .
\]
The product property was noted for each kind of row and column. The
pairings of an entry with itself are $2$ in (C) and $1$ in (A), (B)
and (D).

Consider an earlier entry and a later one with confusable labels. If they
have the same padding element, square or node, both labels belong to one
context, so they are equal and the entries coincide. So these places are
different.

\emph{The earlier entry is in (A).} Its row is the dual of a padding
element. Later columns from (A) are other basis vectors. Later columns
from (B), (C) and (D) are supported on legal positions. The pairing is
zero.

\emph{The earlier entry is in (B), for a square $\mathsf q$.} If the later
one is in (B), for a square $\mathsf q'$, its column sits at a position of
the bottom edge of $\mathsf q'$. By Lemma~\ref{squarerow} the row of
$\mathsf q$ can only be nonzero there if this is also an edge of
$\mathsf q\ne\mathsf q'$. Then $\mathsf q$ is the square below
$\mathsf q'$, which comes later than $\mathsf q'$, a contradiction. If the
later one is in (C) or (D), use the second part of
Lemma~\ref{squarerow}.

\emph{The earlier entry is the root.} Use Lemma~\ref{boundary}.

\emph{The earlier entry is in (D).} Its row is the dual basis vector at the
position between a node and its parent. The only columns of nodes that are
nonzero at this position are those of these two nodes. The parent comes
earlier, and the node itself is excluded.
\end{proof}

\topic{The role of padding}
Rows of squares and the root row can be nonzero at padding elements. This
does no harm, because all padding entries come first, and no later column
has support there. Columns outside (A) must avoid padding, while rows need
not. One cannot simply leave the padding out of a code. With only the
$3E$ legal positions, the same list has $K\cdot3E+4$ entries, four more
than $K$ times the dimension $3E$ of the legal part, but the vectors no
longer factor over a fixed alphabet. This shorter list is enough for
Theorem~\ref{family}.

\section{One directed graph}\label{proof}

\topic{The pairs in each factor}
By Proposition~\ref{count} each entry of the list is a label, together
with a pair (column, row) in the factor $\Q^{32}$ and one in each of the
$m$ factors $\Q^2$. The pairing of the whole entry is the product of the
pairings of the factors, so these are all nonzero. In each factor $\Q^2$
every pair that occurs is one of the six
\[
 (\varepsilon_0,\varepsilon_0^*),\quad(\varepsilon_0,h^*),\quad
 (\varepsilon_1,\varepsilon_1^*),\quad(\varepsilon_1,h^*),\quad
 (h,\varepsilon_0^*),\quad(h,\varepsilon_1^*)
\]
Indeed a column has the factor $h$ only for a node $\mathsf e''$, whose row
is a dual basis vector. Let $B$ be the set of these six pairs. The fourth
and the sixth are never used, since edges point right and up, but they do
no harm.

In the factor $\Q^{32}$, the pairs depend only on parities and on which
edges lie on the boundary. So only finitely many occur, whatever the size
of the grid. Let $\Sigma$ be the following set of pairs.
\begin{itemize}
\item The $32$ pairs of a slot and its dual. These occur in (A) and for
the nodes $\mathsf e''$.
\item For each tag $\tau$ and each sign $s$, the pair
$(\alpha_\tau+s\beta_\tau,\alpha_\tau^*)$, for the nodes $\mathsf e'$.
There are $32$.
\item The pairs for the vertices of the grid. The column and the row
depend only on whether $i$ is $0$, or $m_1$, or even or odd and strictly
between, and likewise for $j$. There are $4\cdot4=16$ pairs.
\item The pairs $(\alpha_1,\psi)$ of \eqref{psi} for the squares. In each
direction, $i$ is $0$, or $m_1-1$, or even strictly between, or odd. This
gives $4\cdot4=16$ quadruples of tags, each with $8$ choices of the signs,
so there are $128$ pairs.
\item One pair for the root.
\end{itemize}
These sets are disjoint, and $|\Sigma|=32+32+16+128+1=209$. For
$m_1,m_2\ge5$ all types of vertices and squares occur, so $\Sigma$ can be
read off from the grid with $m_1=m_2=5$. A smaller grid uses a subset.

\topic{The input}
Let $J_s$ be a two-way clique with $s$ vertices. For a word $w$ and an
integer $t\ge54$ put
\begin{equation}\label{D}
 D_{w,t}=A_w\join\mathcal D(\Sigma)\join\mathcal D(B)\join J_{t-54}.
\end{equation}
Only $A_w$ depends on $w$. If there are $c$ contexts, $D_{w,t}$ has
$20c+209+6+(t-54)$ vertices. It contains a two-way clique $Q$ of size
$20+32+2+(t-54)=t$, made of the labels of one context, the standard pairs
in $\Sigma$, the pairs $(\varepsilon_0,\varepsilon_0^*)$ and
$(\varepsilon_1,\varepsilon_1^*)$ in $B$, and $J_{t-54}$.

\begin{proposition}\label{dichotomy}
If $w\ne1$ in $\Gamma$, then $C(D_{w,t})=t$. If $w=1$ in $\Gamma$, then
$C(D_{w,t})>t$.
\end{proposition}
\begin{proof}
Let $w\ne1$. For every $\eta>0$ the graph $A_w$ has a representation
over $\Q$ of ratio less than $20+\eta$ by Proposition~\ref{nontrivial}.
The graphs $\mathcal D(\Sigma)$ and $\mathcal D(B)$ have representations
over $\Q$ of ratios $32$ and $2$ by Section~\ref{bounds}, and $J_s$ has
one of ratio $s$. Lemma~\ref{upper} gives $C(D_{w,t})\le t+\eta$. The
clique $Q$ gives the lower bound.

Let $w=1$. Then $Z=1$ in $\GG$ by Proposition~\ref{trivial}, and
Sections~\ref{grid} and~\ref{list} apply. Put $\ell=m+2$. Write each entry
of the list as a word of length $\ell$ over $D_{w,t}$, with its label in
the first position, its pair from $\Sigma$ in the second, and its pairs
from $B$ in the other $m$ positions. By Proposition~\ref{count} the
$KL+4=20\cdot32\cdot2^m+4$ words form an ordered list. Indeed, if the
labels of an earlier and a later word are not confusable, there are arcs
in both directions in the first position. If they are confusable, the
pairing of the earlier row with the later column is zero, so one of its
factors is zero, and this is an arc from the earlier to the later word.

Now consider the $t^\ell$ words of length $\ell$ over the clique $Q$. Two
of them that are different are joined in both directions at some position.
Remove the $20\cdot32\cdot2^m$ words whose letters lie in
$A_w,\mathcal D(\Sigma),\mathcal D(B),\ldots,\mathcal D(B)$ in this order
of positions. Add the ordered list in their place, after all remaining
words. A remaining word and a word of the list have letters from different
parts of the join at some position, so there are arcs in both directions.
We obtain an ordered list of $t^\ell+4$ words. By Lemma~\ref{lower},
\[
  C(D_{w,t})\ge(t^\ell+4)^{1/\ell}>t .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The graph $D_{w,t}$ and its clique $Q$ are computed from $w$. An algorithm
as in the theorem would decide the word problem of $\Gamma$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{gaps}]
For (1), a computable $N(D)$ would allow us to decide whether $C(D)>t$ by
computing $a_n(D)$ for $n\le N(D)$. For (2), suppose that $\gamma$ exists.
Given $w$, compute $D=D_{w,t}$ and $\gamma(D)$ and search through all
rational matrices of all sizes for a representation of $D$ of ratio less
than $t+\gamma(D)$. If one is found, then $C(D)<t+\gamma(D)$, so
$C(D)=t$ and $w\ne1$. If $w\ne1$, one exists by the proof of
Proposition~\ref{dichotomy}. So the search would enumerate the words
different from $1$, which is impossible.
\end{proof}

\topic{A small example}
The construction in Sections~\ref{grid} to~\ref{proof} uses nothing about
the contexts except that they have equally many labels and that $Z=1$ can
be derived. Here is a case that can be followed by hand. Take two letters
$Z,x$ and two contexts with $K=2$ labels each. The context $C_1=\{Z,x\}$
has the labels $\lambda_+=(+,+)$ and $\lambda_-=(-,-)$, so it imposes
$Zx=1$. The context $C_2=\{x\}$ has two labels with sign $+$, so it imposes
$x=1$. Together they force $Z=1$, although $\lambda_-$ gives $Z$ the sign
$-1$. Figure~\ref{example} shows the rows $Z$, $x$, blank, blank on a
$3\times3$ grid.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.5cm,y=1.35cm,font=\small,
 vertex/.style={circle,fill=black,inner sep=1.5pt},
 letter/.style={line width=1.7pt},
 blank/.style={line width=.5pt,black!55}]
\foreach \y in {0,1,2,3} \foreach \x in {0,1,2} \draw[blank] (\x,\y)--(\x+1,\y);
\foreach \x in {0,1,2,3} \foreach \y in {0,1,2} \draw[blank] (\x,\y)--(\x,\y+1);
\draw[letter] (0,0)--(1,0); \draw[letter] (0,1)--(1,1);
\foreach \y in {0,1,2,3} \foreach \x in {0,1,2,3} \node[vertex] at (\x,\y) {};
\node[below=2pt] at (.5,0) {$Z$}; \node[above=1pt] at (.5,1) {$x$};
\node at (.5,.5) {$C_1$}; \node at (.5,1.62) {$C_2$};
\foreach \y/\t in {0/{$Z$ --- ---},1/{$x$ --- ---},2/{--- --- ---},3/{--- --- ---}}
  \node[right=10pt] at (3,\y) {$W_\y$:\ \ \t};
\begin{scope}[shift={(6.1,0)},x=1.35cm,y=1.35cm]
\draw[line width=1.1pt] (0,0) rectangle (3,3);
\foreach \x/\y in {0/0,3/0,3/3,0/3} \node[circle,fill=black,inner sep=1.9pt] at (\x,\y) {};
\foreach \x/\y in {1/0,3/1,1/3,0/1} \node[circle,draw,fill=white,line width=.7pt,inner sep=1.7pt] at (\x,\y) {};
\foreach \x/\y in {2/0,3/2,2/3,0/2} \node[rectangle,draw,fill=black!30,inner sep=1.8pt] at (\x,\y) {};
\foreach \x/\v in {.5/{1},1.5/{1},2.5/{-1}} \node[below=3pt] at (\x,0) {$\v$};
\foreach \y/\v in {.5/{1},1.5/{-1},2.5/{1}} \node[right=3pt] at (3,\y) {$\v$};
\foreach \x/\v in {2.5/{-1},1.5/{1},.5/{1}} \node[above=3pt] at (\x,3) {$\v$};
\foreach \y/\v in {2.5/{-1},1.5/{1},.5/{-1}} \node[left=3pt] at (0,\y) {$\v$};
\node[above=2pt] at (1,0) {$-$}; \node[below=2pt] at (1,3) {$-$};
\node[left=3pt] at (3,1) {$+$}; \node[right=3pt] at (0,1) {$+$};
\node at (1.5,1.5) {$C_1,\ \lambda_-$};
\end{scope}
\end{tikzpicture}
\caption{The small example. Left, the grid, with thick lines for the two
edges that carry letters. Unmarked squares may have either context. Right,
the row of the lower left square for the label $\lambda_-$. The sign at
each white node is written inside. Consecutive values agree at the two
white nodes with sign $-1$ and are opposite at every other
node.}\label{example}
\end{figure}

There are $V=16$ vertices, $E=24$ edges and $F=9$ squares, so there are
$72$ legal positions. Here $m=6$ and $L=32\cdot2^6=2048$, and one label
has sign $-1$ on $Z$. The list has $2\cdot1976=3952$ entries for padding,
$18$ for squares, one for the root and $2\cdot63=126$ for the other nodes,
together $4097=2L+1$. The directed graph
$A\join\mathcal D(\Sigma)\join\mathcal D(B)$ has $4+209+6=219$ vertices
and a two-way clique of size $2+32+2=36$, and the list shows that its
capacity is at least $(36^8+1)^{1/8}$. In this case the gain is also
visible directly. The labels $\lambda_-$ and the two labels of $C_2$ form
a two-way clique of size three, so $C(A)\ge3>2$. In the situation of
Theorem~\ref{main} the contradiction $Z=1$ may take arbitrarily many
steps, and the grid turns each derivation into a code.

\topic{The constants}
The numbers $20$, $32$ and $2$ come from five sites with four dimensions
each, from $16$ tags with two slots each, and from the two values of a
bit. We have not tried to find the smallest threshold for which the
theorem holds.

\section{Testing an undirected graph}\label{undirected}
Let $H_w$ be the undirected graph on the labels of $A_w$ in which two
distinct labels are adjacent if they are confusable. Thus $A_w$ is the
directed graph $H_w^*$ of Section~\ref{intro}, and the labels of one
context form an independent set of size $K=20$. If graphs $G,G'$
correspond to $G^*,G'^*$, then $G\sqcup G'$ corresponds to
$G^*\join G'^*$. A representation of $G^*$ over $\F$ has $Y_uX_v=0$ for
all distinct nonadjacent $u,v$. The infimum of the ratios $b/r$ is the
fractional Haemers bound of $G$ \cite{BC}. If $G^*$ and $G'^*$ have
representations of ratios $b/r$ and $b'/r'$, the matrices
$X_u\otimes X'_{u'}$ and $Y_u\otimes Y'_{u'}$ represent
$(G\boxtimes G')^*$ with ratio $bb'/(rr')$. Indeed distinct nonadjacent
vertices of $G\boxtimes G'$ are distinct and nonadjacent in one of the two
coordinates. By Lemma~\ref{upper}, these ratios bound $\Theta$ from above.

The pairs $(x,y)$ themselves are a representation of $F_d^*$ over $\F_q$ of
ratio $d$, and the $d$ standard pairs are independent. So
$\alpha(F_d)=\Theta(F_d)=d$.

\begin{proof}[Proof of Theorem~\ref{family}]
Let $w\ne1$. By Proposition~\ref{nontrivial} over $\F_q$ and the remarks
above, $\Theta(H_w\boxtimes F_d)\le(20+\eta)d$ and
$\Theta(H_w\sqcup F_d)\le20+\eta+d$ for every $\eta>0$. The independent
sets of sizes $20$ and $d$ give the lower bounds.

Let $w=1$. By Propositions~\ref{trivial} and~\ref{count} we have the list
of Section~\ref{list}. Omit part (A) and restrict all rows to the legal
positions. Put $c=3E$. This leaves an ordered list of
$M=Kc+4$ triples $(\lambda_i,x_i,y_i)$ of labels, columns and rows of
length $c$, with integer entries, with $y_ix_i\in\{1,2\}$, and with
$y_ix_j=0$ whenever $i<j$ and $\lambda_i,\lambda_j$ are confusable. As $q$
is odd, we can read the entries in $\F_q$ and scale $y_i$ so that
$y_ix_i=1$.

As in the proof of Lemma~\ref{lower}, for every $n$ there is a set $T$ of
at least $M^n/(n+1)^M$ words $I=(I_1,\ldots,I_n)$ over $\{1,\ldots,M\}$
with the same number of occurrences of each symbol. Since $M>Kc$, we have
$|T|>(Kc)^n$ for some $n$, which we fix. Put $d=c^n$ and send $I\in T$ to
\[
 \bigl(\lambda_{I_1},\ldots,\lambda_{I_n},\,f_I\bigr),\qquad
 f_I=(x_{I_1}\otimes\cdots\otimes x_{I_n},\
      y_{I_1}\otimes\cdots\otimes y_{I_n})\in F_d ,
\]
a vertex of $H_w^{\boxtimes n}\boxtimes F_d$. Let $I\ne J$ in $T$. If
$\lambda_{I_s}$ and $\lambda_{J_s}$ are not confusable for some $s$, the
images are distinct and nonadjacent. Otherwise choose $s$ with $I_s<J_s$
and $s'$ with $J_{s'}<I_{s'}$. Then $y_{I_s}x_{J_s}=0$ and
$y_{J_{s'}}x_{I_{s'}}=0$, so both cross products of $f_I$ and $f_J$ are
zero. Hence $f_I$ and $f_J$ are distinct and not adjacent. So the image is
an independent set of size $|T|>K^nd$.

Together with $n-1$ further copies of the independent set of size $d$ in
$F_d$, this gives
$\alpha\bigl((H_w\boxtimes F_d)^{\boxtimes n}\bigr)\ge|T|\,d^{n-1}>(Kd)^n$.
For the union, consider the vertices of $(H_w\sqcup F_d)^{\boxtimes(n+1)}$
with all coordinates in the independent sets of sizes $K$ and $d$. There
are $(K+d)^{n+1}$ of them, and they are independent. Replace the $K^nd$
of them that have the first $n$ coordinates in $H_w$ and the last in $F_d$
by the image of $T$. Words with different patterns of components remain
nonadjacent. So
$\alpha\bigl((H_w\sqcup F_d)^{\boxtimes(n+1)}\bigr)>(K+d)^{n+1}$. This
proves (2).

An algorithm that tells (1) from (2) would decide the word problem of
$\Gamma$. For the last statement, let first $w\ne1$ and use
Proposition~\ref{nontrivial} over $\R$. Its matrices have
$X_v^{\mathsf T}X_v=I_r$ and $X_u^{\mathsf T}X_v=0$ for distinct
nonadjacent $u,v$, in dimension $b$ with $b/r<20+\eta$. Let
$P_v=X_vX_v^{\mathsf T}$, a projection of rank $r$. The unit vectors
$r^{-1/2}P_v$ and $b^{-1/2}I_b$ in the space of $b\times b$ matrices with
the trace inner product form an orthonormal representation with handle in
the sense of Lov\'asz \cite{Lovasz}, since $P_uP_v=0$ for distinct
nonadjacent $u,v$. Each squared inner product with the handle is
$r/b$. So $\vartheta(H_w)\le b/r$, and letting $\eta\to0$ gives
$\vartheta(H_w)\le20$. As $20\le\alpha\le\Theta\le\vartheta$, the promise
holds whenever $w\ne1$. Now suppose an algorithm distinguished the two
cases on all inputs that satisfy the promise. Given any $w$, we could
first decide whether $\vartheta(H_w)\le20$. This is possible because
$\vartheta$ is the optimum of a semidefinite program with integer data,
and the comparison is a sentence about real numbers, decidable by
Tarski's theorem. If $\vartheta(H_w)>20$, then $w=1$. Otherwise the promise holds
and the algorithm applies. This would again decide the word problem.
\end{proof}

\topic{One spectral point for all tests}
The infinitely many tests in Theorem~\ref{family} are equivalent to the
existence of a single graph parameter. Write $G\leqslant G'$ if there is a
map from the vertices of $G$ to those of $G'$ that sends distinct
nonadjacent vertices to distinct nonadjacent vertices. Let $\mathcal X$ be
the set of maps $\phi$ from finite graphs to $\R_{\ge0}$ that are monotone
for $\leqslant$, additive under $\sqcup$, multiplicative under
$\boxtimes$, and equal to $1$ on the one-vertex graph. Zuiddam's theorem
\cite[Theorem~1.1]{Zuiddam} states that
\begin{equation}\label{spectrum}
   \Theta(G)=\min_{\phi\in\mathcal X}\phi(G).
\end{equation}
Let $\minrk_q(G)$ be the least rank of a matrix over $\F_q$, indexed by the
vertices of $G$, with nonzero diagonal and with zeros at all pairs of
distinct nonadjacent vertices.

\begin{proposition}\label{spectral}
Let $q$ be a prime power, let $K\ge1$, and let $H$ be a graph with
$\alpha(H)\ge K$. The following are equivalent.
\begin{enumerate}
\item[\textup{(a)}] $\Theta(H\boxtimes F_d)=Kd$ for every $d\ge1$.
\item[\textup{(b)}] $\Theta(H\sqcup F_d)=K+d$ for every $d\ge1$.
\item[\textup{(c)}] Some $\phi\in\mathcal X$ has $\phi(H)=K$ and
$\phi(G)\le\minrk_q(G)$ for every finite graph $G$.
\end{enumerate}
\end{proposition}
\begin{proof}
Every $\phi\in\mathcal X$ satisfies
$\alpha(G)\le\phi(G)\le|V(G)|$, by comparing $G$ with edgeless graphs,
on which $\phi$ counts vertices. Assume (c). Since $\minrk_q(F_d)\le d$,
with the matrix of all products $yx'$, the formula \eqref{spectrum} gives
$\Theta(H\boxtimes F_d)\le Kd$ and $\Theta(H\sqcup F_d)\le K+d$.
Independent sets give equality, so (a) and (b) hold.

Assume (a) or (b), and for each $d$ let $\phi_d$ attain the minimum in
\eqref{spectrum} for the graph in question. As $\phi_d(H)\ge K$ and
$\phi_d(F_d)\ge d$, both are equalities. If $e<d$, then $F_e$ together
with $d-e$ isolated vertices maps to $F_d$, using the first $e$
coordinates for $F_e$ and the standard pairs of the other coordinates for
the isolated vertices. So $\phi_d(F_e)+d-e\le d$, and $\phi_d(F_e)=e$. The
sets
\[
 \mathcal X_d=\{\phi\in\mathcal X:\phi(H)=K,\ \phi(F_e)=e
 \text{ for }1\le e\le d\}
\]
are therefore nonempty. They decrease with $d$. All conditions that define
them are closed, and $\phi(G)\in[0,|V(G)|]$, so they are compact for
pointwise convergence. Hence some $\phi$ lies in all of them. Let $G$ be a nonempty
graph with $\minrk_q(G)=d$, and factor a matrix that attains it as $YX$
through $\F_q^d$, with the rows scaled so that the diagonal is one. Sending
a vertex to its column of $X$ and its row of $Y$ shows $G\leqslant F_d$.
So $\phi(G)\le\phi(F_d)=d$, which is (c).
\end{proof}

\noindent Theorem~\ref{family} thus says that no algorithm decides, on the
graphs $H_w$, whether a spectral point as in (c) exists for $K=20$.

\section{What is open, and what was checked}\label{scope}
\topic{Why a single undirected graph is different}
In the proof of Theorem~\ref{main} the type classes of
Lemma~\ref{lower} turn an ordered list into a code. For two words $I,J$
they supply a position with an arc forwards and a position with an arc
backwards, but usually not the same position. An undirected graph needs
one position where both products vanish. In Theorem~\ref{family} this is
achieved by putting the whole tensor product into one vertex of $F_d$.
The price is that $d$ grows with the length of the derivation, so the test
graph is not fixed. Making all arcs of $\mathcal D(\Sigma)$ and
$\mathcal D(B)$ two-way does not help, since it can raise their capacities.
Whether $\Theta(G)>t$ is decidable for a single input graph $G$ remains
open here, as does the smallest threshold for directed graphs.

\topic{External inputs}
Theorem~\ref{main} and Corollary~\ref{gaps} rest on
Theorem~\ref{source}, which is published, and otherwise on the proofs
given here. Theorem~\ref{family} uses in addition the basic properties of
the Lov\'asz number and Tarski's decision procedure, both only for the
final promise. Proposition~\ref{spectral} uses Zuiddam's theorem. The
preprints \cite{Zhou,Goel,Shah,Nunley,BMZ,Ganz,FH} are cited for context
only.

\topic{Finite checks}
The accompanying script uses only the Python standard library. It builds
$\Sigma$ and $B$ and confirms their sizes and cliques. For the small
example and for a second one with words of two letters, a slide and a
$3\times5$ grid, it writes out all $4097$ and $32770$ words, padding
included, and confirms that every earlier word sends an arc to every later
word. An example with a false relation fails, as it should. It builds the
five-site model for an infinite cyclic group with the generator as query,
approximated by cycles of length $7$ and $8$. There, for one choice of
sites and all labels, it compares commutation, products and multiplicities
in the contexts of types (3) to (5) with the tables of labels. Finally it follows
Section~\ref{identity} for the empty word $w$ and obtains an explicit
derivation of $Z=1$ with $1140$ steps. Each step replaces one block of
letters inside one context and is tested against all $20$ labels of that
context. The slides of Lemma~\ref{rows} are not counted. These checks do not touch the limits in
Section~\ref{models} or the undecidability of the word problem.

\end{document}